\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=1.18in]{geometry}
\usepackage{booktabs,tabularx}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Short jumps and Brownian sensitivity in critical Voronoi percolation},
  pdfauthor={Mark Gladden - Astra 6.3},
  pdfsubject={Probability theory (MSC 60K35)},
  pdfkeywords={Voronoi percolation, dynamical percolation, moving nuclei, Brownian motion, noise sensitivity, Poisson chaos, pivotal points, quenched scaling limits}
}
\title{Short jumps and Brownian sensitivity\\in critical Voronoi percolation}
\author{Mark Gladden - Astra 6.3\\[2pt]\small EQP.ai research laboratory}
\date{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}
\numberwithin{equation}{section}
\newcommand{\e}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}
\newcommand{\rd}{\mathrm d}
\newcommand{\absent}{\star}
\newcommand{\spec}{\mathrm{sp}}
\newcommand{\J}{J_1}
\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We study critical full-plane Poisson--Voronoi percolation with moving nuclei. Our results assume the scalar Cardy formula and specified intermediate results of the OpenAI preprint From critical crossings to quenched near-critical universality in Voronoi percolation, including its protected annular exchange. Let the mesh be $\varepsilon$ and let $r$ be the reciprocal mean number of flip-pivotal nuclei for the unit square. For independent disk jumps of radius $\varepsilon s$ with colors retained, an explicit midpoint Palm ratio specifies the jump rate for which the joint crossing paths converge to triangular dynamical percolation when $0<s\leq1$ and $r/s\to0$. The convergence also holds conditionally in probability given the uncolored trajectories. For retained-color Brownian motion, the conditional law of any fixed finite crossing vector at times $0$ and $t_\varepsilon$ converges in probability to a common critical sample if $t_\varepsilon/(\varepsilon r)^2\to0$ and to two independent critical samples if $t_\varepsilon/(\varepsilon r)^2\to\infty$. The Brownian result is limited to these two-time regimes. We also identify path clocks for births, deaths, redraws and spread-out relocation, and compare the spatial Poisson and color spectra.
\end{abstract}

\section{Introduction and statements}

Consider the black left--right crossing of a unit square. A nucleus that is pivotal for a color flip contributes half a switch on average to a fair redraw. The crossing value in the nucleus's absence lies between its values with a white and with a black nucleus. Hence, at the same per-particle rate and with immigration intensity equal to the equilibrium particle intensity times that rate, death and fair immigration each give the same initial mean switch rate as redraw. To identify a path law one must also compare successive configurations and simultaneous changes of several crossings. For motion, a short displacement usually leaves the local incidences intact, even where changing the color could change a crossing. The probability of changing those incidences enters the clock.

Take a Poisson process of intensity $m=\e^{-2}$ on $\mathbb R^2$, with independent fair bits, and the Voronoi cells of the full process. The comparison model uses the triangular lattice of edge length $\e$, with counting density $m=2/(\sqrt{3}\e^2)$, its hexagonal cells and independent fair bits. A test is a closed polygonal disk with two disjoint closed target arcs marked in its boundary in quad order. A crossing means that a black continuum inside the disk meets both target arcs. Fix an enumeration of all such rational polygon tests. Write $I_Q$ for the indicator of $Q$, $Q_*$ for the unit square with vertical targets and $N_*$ for its number of flip-pivotal sites. In each model set
\[
                         r=(\E N_*)^{-1}.
\]
The superscript $\triangle$ specifies this normalization in the triangular model when needed. A redraw uses a fresh fair bit. A crossing cylinder is a fixed bounded real function of finitely many crossing indicators. It can use two independent sets of bits on the same geometry.

Write $\mathcal V=\{0,1\}^{\mathbb N}$ with distance $\sum_{j\ge1}2^{-j}|v_j-w_j|$. Path convergence on $[0,T]$ uses $D([0,T],\mathcal V)$ and one $\J$ time change for the vector. Weak convergence in probability of conditional laws refers to this Polish path space or its finite-vector version.

Define $Q_0=[-1,1]\times[-1/2,1/2]$ with vertical targets and put $G=I_{Q_0}$. In an ordinary critical Poisson background let $S_C$ be the probability that flipping the bit of a nucleus added at zero changes $G$. For $U$ uniform in the unit disk, let $S_M(s)$ be the probability of a change between two insertions at $-\e sU/2$ and $\e sU/2$, with the same independent fair bit at both positions. The midpoint in this definition is fixed. Define
\begin{equation}
                  a_s=\frac{S_M(s)}{S_C},\qquad c_\e(s)=2a_s.
                  \label{eq:clock}
\end{equation}
Let $B_s$ be the positive generator of independent rate-one jumps by $\e sU$, carrying the bits, and let $D$ be the positive generator of rate-one redraws at each nucleus. For two labels, $D$ sums independent redraw generators on the two labels and $B_s$ moves both labels together. All norms below are for the critical equilibrium law at the given mesh.

\begin{theorem}[Short jumps]\label{th:short}
Assume the critical inputs in Assumption~\ref{as:critical} from the OpenAI preprint \cite{critical}. Uniformly for $r\le s\le1$,
\begin{equation}
 c_\e(s)\asymp s,\qquad
 \left\|\frac r s\big(B_s-c_\e(s)D\big)F\right\|_2^2
                  \le C_F\frac r s+o_F(1)
                  \label{eq:genmain}
\end{equation}
for each one- or two-label crossing cylinder $F$. If $H_\e(s)$ is the expected number of actual unit-square switches per unit time at rate one, then $c_\e(s)=2rH_\e(s)+o(s)$ uniformly on this range.

For sequences $0<s\le1$ with $r/s\to0$, the crossing paths for jumps at rate $r/c_\e(s)$ converge on each compact time interval to the triangular rate-$r^\triangle$ redraw limit $X$. They also converge weakly in probability given the uncolored trajectories, including the identities and jump times. The same limit holds with $2rH_\e(s)$ in the rate denominator. The path limit at $s$ of order $r$ remains open.
\end{theorem}

\begin{theorem}[Crossing paths and other clocks]\label{th:paths}
Under Assumption~\ref{as:critical} the triangular redraw limit $X$ exists in the path space above. In the following table, $X(vt)$ is the limit in each row, with $v$ the indicated speed. Conditional convergence means weak convergence in probability given the uncolored histories, with particle identities and all event times, including the rings for redraws.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}Xcl@{}}
\toprule
Poisson dynamics in the displayed time & $v$ & Convergence \\
\midrule
Fair redraw at rate $r$ & 1 & Conditional \\
Death at rate $r$ & 1 & Conditional \\
Fair immigration at intensity $mr\,\rd x\,\rd t$ & 1 & Conditional \\
Death and fair immigration at the preceding rates & 2 & Conditional \\
Black death at rate $r$ and black immigration at intensity $(mr/2)\,\rd x\,\rd t$ & 1 & Annealed \\
Spread-out relocation at rate $r$, retaining or freshly drawing the bit & 2 & Conditional \\
Spread-out relocation of black nuclei at rate $r$, carrying their bits & 1 & Annealed \\
\bottomrule
\end{tabularx}
\end{center}
The spread-out kernel is a symmetric Markov kernel with area density bounded by $C/d_\e^2$ and support at uniformly bounded jump distance, where $0<d_\e\le1$ and $\e/d_\e\to0$.

For the first five rows, each finite vector of paths also converges in annealed total variation. For fair redraws the expected conditional total variation distance for a finite vector given just the initial tessellation tends to zero. In the fair models one may combine redraw, death and immigration with rates $ra(x,u)$, $rd(x,u)$ and intensity $mr b(x,u)\,\rd x\,\rd u$. The profiles are bounded and nonnegative. They may be finite polygonal spatial steps with bounded measurable time coefficients, or uniform limits of such steps on compact space-time sets. The limiting law in this comparison is the path limit of triangular redraws with profile $a+d+b$. If the profiles are constant in space, this law is that of $X(\int_0^t(a+d+b)(u)\,\rd u)$.

For the fair profile comparison, the list of visible changes of a fixed finite vector on $[0,T]$ also converges weakly, with its times, locations and types. The untyped list records the initial vector and the successive changed vectors with their times and locations, and has the same limit as the triangular reference list. In the limit, conditional on this list, the types are independent with probabilities $a/(a+d+b)$, $d/(a+d+b)$ and $b/(a+d+b)$ at each listed location and time. The list almost surely has no entry where $a+d+b=0$. One event changing several coordinates contributes one entry.

The complete vector has a continuous projection on its closed state domain to Schramm--Smirnov quad space. The homogeneous reference projects to the Garban--Pete--Schramm process at a unique deterministic time multiple set by the normalization above. The path conclusions of this theorem and Theorem~\ref{th:short} also hold after this projection.
\end{theorem}

\begin{theorem}[Brownian observations]\label{th:brown}
Under Assumption~\ref{as:critical}, move the nuclei by independent standard planar Brownian motions, retaining their colors. For every fixed finite vector of crossings $V$, all sufficiently small $\e$ and every $t\ge0$,
\[
                      \PP(V_0\ne V_t)\le C_V\frac{\sqrt t}{\e r}.
\]
If $t_\e/(\e r)^2\to0$, the law of $(V_0,V_{t_\e})$ given the uncolored trajectories converges in probability in total variation to the law of one critical sample used at both times. If $t_\e/(\e r)^2\to\infty$, that conditional law converges in probability in total variation to the law of two independent critical samples. In the latter regime, the unit-square crossing sign has correlation tending to zero. The limit at a fixed positive multiple of $(\e r)^2$ remains open, as does a Brownian crossing-path limit.
\end{theorem}

\begin{theorem}[Spatial spectra]\label{th:spec}
Under Assumption~\ref{as:critical}, let $F$ be a crossing cylinder of one label with positive limiting second moment. Sample its squared Poisson chaos kernels with weights $n!$ and normalization $\E F^2$, resolving each mark in the orthonormal basis of the constant and mean-zero directions. Let $P$ count all sampled positions and $C_m$ count the mean-zero slots. Then $C_m$ has the mixture of conditional Walsh spectral laws with geometry weighted by the conditional norm squared. As random finite measures with the weak topology,
\[
                           (rC_m,rP)\ \Longrightarrow\ (S_F,2S_F),
\]
where $S_F$ is the triangular spatial Walsh spectral limit in the same normalization. The conditional Walsh law of the scaled color spectrum given the tessellation converges to the law of $S_F$ weakly in probability. For each fixed box $B$ there is an explicit $\kappa>0$ in \eqref{eq:kappa} such that for each deterministic real measurable $|h|\le1$ supported in $B$,
\begin{equation}
                  \E_{\spec}|r(P-2C_m)(h)|^2\le C_{F,B}\e^\kappa .
                  \label{eq:spectralclaim}
\end{equation}
The constant $C_{F,B}$ is independent of the prescribed test $h$. In the alternative orthonormal basis of normalized actual-color indicators, the black and white spatial counts, each scaled by $r$, converge jointly to $(S_F,S_F)$.
\end{theorem}

The proof first develops a relative exchange of local crossing responses and constructs the reference paths from signed histories. A spread-out kernel gives a small Poisson gradient overlap. At radius $\e s$ that overlap need no longer be small. The short-jump comparison instead retains a factor $s$ for every separated moving annotation through the exchange. The generator square then isolates the close and repeated nuclei in \eqref{eq:genmain}. Semigroup comparison gives finite-time observations, and a second moment of the outgoing rate gives joint path tightness. The Brownian upper regime uses the two-time semigroup estimate with a scale chosen from the elapsed heat time.

\paragraph{Related results.}
Ahlberg and Baldasso \cite[Theorem~1.3 and p.~6]{ab} prove noise sensitivity for uniform relocation in a bounded model and ask about movement of one color and Brownian displacement. Vanneuville \cite[Theorems~1.1--1.3 and~1.7]{van} treats exceptional times under long-jump hypotheses and gives the sharp frozen-cell redraw threshold. The discussion after Theorem~1.7 suggests extending the frozen scale to L\'evy motion. In intensity-one coordinates, dilating space by $\e^{-1}$ dilates Brownian time by $\e^{-2}$, so the two-time scale here is $r^2$. For example, time $r^{3/2}$ is in the decorrelation regime and its ratio to the frozen time $r$ tends to zero. With intensity $m=\e^{-2}$, times of order $1/m$ discussed in \cite{ab} lie above $(\e r)^2$ in our full-plane model. Goel \cite[Theorem~1.4 and \S\S5.1--5.2]{goel} states a power-normalized frozen threshold and exceptional-time estimates for frozen dynamics and for a mixed model with refreshment.

Bhattacharjee, Peccati and Yogeshwaran \cite[Theorem~1.4, \S2.3, proof of Proposition~3.15 and Proposition~3.16]{bpy} give the turnover decorrelation threshold, a first-moment relation with a factor of two, and a covariance comparison with frozen redraws. Garban, Holden, Sep\'ulveda and Sun \cite[Proposition~4.1]{ghss} use inhomogeneous dynamics to identify a triangular spatial spectral limit.

\paragraph{A finite-box example.}
In a box with mean Poisson count one, let the observable be the signed color of the unique nucleus, with value zero when the count differs from one. With rate-one redraws the count is fixed and the normalized correlation is $e^{-t}$. For stationary turnover in this box, each nucleus is removed at rate one and immigrants enter at total rate one with independent fair colors. This model has no movement across the boundary. If the initial nucleus dies, any final unique immigrant has an independent color and contributes zero to the correlation. If the initial nucleus survives, the final count equals one precisely when no immigrant remains. Survival has probability $e^{-t}$. Independently, immigrants still present at $t$ have Poisson mean $\int_0^t e^{-(t-u)}\,\rd u=1-e^{-t}$. The normalized correlation is therefore $\exp[-t-(1-e^{-t})]$. Its slope at zero is $-2$, and its values at positive times differ from $e^{-2t}$. This example concerns turnover of a count observable. The crossing clocks below use spatial response estimates.

\section{Critical inputs and two spatial estimates}
\label{sec:inputs}

\begin{assumption}\label{as:critical}
We assume the scalar critical Cardy formula of \cite[Hypothesis~1.1]{critical} for fixed quads \cite{cardy}, together with the following results and intermediate estimates of \cite{critical}.
\begin{enumerate}
\item Use Lemmas~2.1--2.3, edge estimates of Lemma~2.11 including the ensuing discussion of oblique sides, and Lemma~2.12. These give the uniform critical arm, necessary-arm and buffered localization estimates specified below.
\item Use Propositions~2.4 and~4.5 for fixed polygon crossing probabilities and finite joint critical tables with prescribed positive-size squares, including converging placements and conditionally independent replicas. Use Lemma~6.1, Proposition~6.2 and Lemmas~7.1--7.2, specifically (42)--(43), (53)--(54) and (57), for the square response, centered binary site kernels, the rectangle amplitude and conversion to the unit-square normalization.
\item Use the fixed-scale trimming and guarding in Lemmas~2.7, 2.9--2.10 and~6.3--6.4, and the protected exchange in \S\S6.3--6.5. In particular, Lemmas~6.5--6.6 and (46)--(52) give transmission of one bit through the four sewings, and the one-trial comparison with all other trials still failed, with a uniform constant for fixed layout ratios and tolerances. We use the deterministic four-run cycle implication from the proof of Lemma~6.4 on screened annuli.
\end{enumerate}
\end{assumption}

Put $b_\e=B_0\e$, let $A(u,v)$ be the critical four-arm probability with the conventions of \cite[Lemma~2.1]{critical}, and set $\alpha_\e=A(b_\e,1)$. Inverted annuli have cost one, and starts below $b_\e$ are clipped. For constants $1<g<2$ and $\alpha>0$ we have, in each model,
\begin{equation}
 c(u/v)^g\le A(u,v)\le C(u/v)^{1+\alpha},\qquad
 mr\alpha_\e\asymp1,\qquad c\e^{1-\alpha}\le r\le C\e^{2-g}.
 \label{eq:arms}
\end{equation}
We use quasi-multiplicativity, a power upper bound on one arm, a five-arm cost $C(u/v)^2$ for four alternating arms and a fifth disjoint arm, and a straight-side three-arm cost bounded by the four-arm cost at the same radii. In the Poisson model the conditional arm probabilities have second moment bounded by a constant times the square of their annealed probabilities, including the straight-side probes in the half-plane range of \cite[Lemma~2.1]{critical}. The Poisson inputs there refer to \cite[Theorem~1.4, Remark~4.1, (3.2), (4.1), and Propositions~3.1--3.4 and~6.2]{qvan}. The three-arm comparison at arbitrary triangular orientations uses the buffered block iteration following Lemma~2.11 of \cite{critical}, with a triangular lower-bound exponent strictly between $5/4$ and $4/3$. These power and moment bounds apply uniformly for varying radii above $b_\e$. All uses of critical convergence, typical local crossing lower bounds and fixed-scale arm concentration in the trials keep the radii fixed in the mesh limit.

A screen at shell scale $u$ can fail with probability at most $C\exp[-c(u/\e)^2]$. To allow failures, group by the outermost failed shell and keep the necessary probe beyond it with spare buffers. For a start $l\ge b_\e$, the cost relative to $A(l,v)$ is bounded by a sum of $C(t/l)^g\exp[-c(t/\e)^2]$ at dyadic $t\ge l$. The relative tail above $M b_\e$ tends to zero at microscopic starts comparable to $b_\e$. The necessary arms are in a common agreement region of the compared tilings. Screened probes with disjoint enlarged supports are functions of disjoint ordinary spatial restrictions.

Here and below constants can depend on the fixed list of tests, on its containing box and on the number of labels. An annotation is a deterministic candidate position with several allowable color or occupancy settings. In a two-label comparison the tilings may be evaluated separately for different settings. Let $U_k$ be the event that each of $k$ distinct centers has some setting change that affects a tested crossing, for some choices at the other centers. Its witnesses may differ. First consider candidates at fixed positions whose states are $0,\absent,1$, with $\absent$ meaning absence. For the lattice the candidates may be treated as ordinary sites with specified bits. Let $\sigma$ be area or triangular counting volume $m^{-1}\sum_x\delta_x$.

\begin{lemma}[Absolute bounds]\label{lem:forest}
For a fixed box $B$, with coincidences excluded, and $1<p<2/g$,
\begin{align}
 \frac{(mr)^k}{k!}\int_{B^k}\PP(U_k)\,\rd\sigma^k
      &\le C^k k^{-(1-g/2)k},&
 \|(mr)^k\PP(U_k)\|_{L^p(B^k,\sigma^k)}&\le C_{k,p}.
 \label{eq:forest}
\end{align}
Let $L_0>0$ be fixed and small, let $\mathcal R$ be the set of vertices and marks of the tests, and write
\[
 q_0(t)=A((t\vee b_\e)\wedge L_0,L_0)^{-1},\qquad
 J_0(x)=1+\sum_{z\in\mathcal R}q_0(|x-z|).
\]
Then on bounded boxes
\begin{equation}
 \PP(U_2(x,y))\le C\alpha_\e^2
 \big[J_0(x)J_0(y)+(J_0(x)+J_0(y))q_0(|x-y|)\big].
 \label{eq:twoforest}
\end{equation}
For a nonnegative area kernel $k(x,y)$ with both marginals bounded by area and density bounded by $C/d^2$, $b_\e\le d\le1$, in the Poisson model,
\begin{equation}
 rm\int k(x,y)\PP(U_2(x,y))\,\rd x\,\rd y
                       \le C'(\e/d)^{1+\alpha}.
 \label{eq:overlap}
\end{equation}
\end{lemma}

\begin{proof}
Use the clipped merging forest of \cite[Proposition~5.1, proof of (30)--(35)]{critical} on all candidate sites, including those sometimes absent. Identify all vertices and marks with a common sink for Kruskal's algorithm. Accept edges of length clipped below at $b_\e$ until a small fixed scale $L_0$. Each ungrounded component has a life $[u,v]$ with fixed site set and diameter $D_0$. About one representative use a probe from $C_0\max(u,D_0)$ to $c_0v$. It is empty if these radii are reversed. The event $U_k$ forces some influence at the representative. The occupancy screen excludes annotations from the agreement buffer in either tiling, so \cite[Lemma~2.2]{critical} gives alternating arms or the bulk-to-straight-side transition. The constants and $L_0$ can be chosen so the probe encounters at most one straight side of its test, with all its marks and corners outside the buffer. There are finitely many choices of test and label per life. This costs at most a constant per life, regardless of how many settings can witness that influence. A descendant buffer is inside the diameter margin of its ancestor. Incomparable lives have site sets at distance at least the larger death scale, since an earlier edge would have joined them or grounded the later component. Thus their buffers are disjoint. The outermost-failure sum keeps this disjointness. Multiplication bounds the probability of $U_k$ itself, before any signed weights are integrated.

Replacing diameter cutoffs by $u$ costs at most a constant per life times the exponential of $g\sum\int_u^v\one_{t<D_0}\,\rd t/t$. A live component has diameter at most the sum of its internal accepted edge lengths. Disjoint live components charge each edge at most once at a given time. An edge of length $\ell$ therefore costs at most $\int_\ell^\infty\ell\,\rd t/t^2=1$ in this sum. There are at most $k$ edges and $2k$ lives. Telescoping the probe costs gives $C^k\alpha_\e^k\prod_f A(\ell_f,L_0)^{-1}$. Each factor is at most $C\ell_f^{-g}$. For the first bound of \eqref{eq:forest}, designate lengths below $k^{-1/2}$ as short. Bound long factors by $C k^{g/2}$ and integrate short leaves successively at cost $C k^{-(2-g)/2}$ per edge. The short forest has at most one fixed root in any component. The same integration bound holds for counting volume, with the clipping at $b_\e$ and no coincident sites. After extracting $(C k^{g/2})^k$, summing choices of short edges costs at most $(1+1/k)^{(k+|\mathcal R|)^2}$. Divide by $k!$ and use \eqref{eq:arms}. For the second bound there are finitely many forests at each $k$. Apply leaf integration with exponent $gp<2$. In particular a strip of width $\rho$ about diagonals or polygon edges has normalized integral $O_{k,p}((\rho+\e)^{1-1/p})$.

With two sites the forest has separate root attachments, or one joining edge and at most one root attachment, with missing edges also allowed. The unweakened inverse arm factors give \eqref{eq:twoforest}. On the box $J_0$ has bounded integral. For a density of mass at most one bounded by $C/d^2$, the integral of $q_0(|y-z|)$ is at most $C/A(d,1)$ uniformly in $z$. Outside distance $d$ use monotonicity of the inverse arm factor and bounded changes of the outer radius. Inside $d$, quasi-multiplicativity and the power lower bound give an extra factor at most $C(d/|y-z|)^g$, which is integrable against the bounded density. Apply this bound to $J_0(y)$ and $q_0(|x-y|)$, using the row or column marginal according to the remaining $J_0$ factor. Outside an enlarged fixed box, a distant insertion witness requires its cell to reach the tested compact, even if the other candidate is present. An empty-ball bound using a finite net there gives $C\exp[-c\,\mathrm{dist}(x,\bigcup Q)^2/\e^2]$. Integrate against the appropriate marginal. This yields $C\alpha_\e/A(d,1)$ plus an exponentially small error in \eqref{eq:overlap}. Quasi-multiplicativity and \eqref{eq:arms} give the stated power, including when $d=R\e$ for a large fixed $R$.
\end{proof}

For later use we record a consequence for centered binary histories on separated compact interiors. A history assigns a bit at each of finitely many labeled times and its signed weight has total mass zero, with one active label per site. At fixed degree $k$, every such kernel, multiplied by $(mr)^k$, has a common continuous limit in the two models. The setup of \cite[\S6.1]{critical} explicitly permits one or two color replicas, one active replica per insertion, and arbitrary signed weights of bounded variation and total mass zero on that replica's finite history space. In this setup \cite[Lemma~7.1, (54)]{critical} approximates the kernel with normalization $(mq)^k$, $q=(\E N(Q_0))^{-1}$, by $(mqS_C)^k$ times the forced-square kernel divided by the $k$th power of the forced-square reference response. The ordered approximation error vanishes as the square radius goes to zero after the mesh limit. For fixed sufficiently small square radius, Proposition~4.5 gives convergence along convergent locations and Lemma~6.1 gives a positive denominator. Compactness gives uniform convergence there. The continuous approximants are uniformly Cauchy by comparing both to the site kernels, and the convergence also holds along lattice tuples. Lemmas~7.1--7.2 supply $mqS_C\to c>0$ and a common positive limit of $r/q$. This gives the claim for all centered signed weights on the finite table. In particular it applies to nonmonotone time words. The degree-zero joint law, including independence of limiting color replicas, comes from Proposition~4.5.

\section{Exchange with a fixed square}
\label{sec:exchange}

We describe the form of the relative exchange used twice below. Fix separated compact interior locations for the tests. At one location $x$ take independent source environments for a tested response and a reference crossing. One instruction is confined to a microscopic neighborhood of $x$. The other forces the cells meeting $x+[-h,h]^2$, for $h$ fixed in the mesh limit. The reference boundary and all other instructions are outside the disk of trials at $x$. An additional spectator label, when needed, is protected in both backgrounds. We use the exchange of \cite[\S\S6.3--6.5, (46)--(52)]{critical} in its original microscopic-site and fixed-square scale order.

Here are the features of the relative error argument that are needed for the extensions. At fixed small radius $R$ around $x$, each nonzero product on either side forces an active probe at each source, from the respective instruction radius to $R$. Other centers supply disjoint probes. Screen failures above $M b_\e$ for the microscopic source cost $\delta(M)\alpha_\e A(h,1)$, by retaining the other source probe and summing the outermost failure. A microscopic start enlarged by a fixed factor changes constants in this estimate. The corresponding square error is $o_\e(\alpha_\e A(h,1))$ at fixed $h$. The remaining necessary event $E$ is the pair of screened probes, of probability at most $C(M,R)\alpha_\e A(h,1)$. The event can be chosen separately for each orientation of the comparison.

The protection annulus lies between a fixed radius of order $l_*$ and $R$, outside all trials. If the spectator label sees a change below it, it requires its own active-scale four-arm probe there. Keep the active probe below this annulus and use the conditional second-moment estimate on its common geometry above. The relative cost of a failure of protection on $E$ is at most $C(M,R)A(l_*,R)+o_\e(1)$. Fixed-scale geometry failures can be estimated by keeping probes on both sides of their support. Fixed-ratio costs omitted there have mesh-uniform lower bounds. This also works on sewn combinations, since any fixed independent inside and outside combination has the ordinary law.

At each trial, a trim or geometry disqualification $B_j$ has relative cost at most a prescribed tolerance in the mesh limsup, by \cite[(48), (50) and Lemma~2.9]{critical}, keeping the probes outside the collar. On the remaining part, the one-trial comparison of \cite[Lemma~6.6, (51)]{critical} bounds $\PP(E\cap N\cap B_j^c)$ by $C_*$ times the probability of $E$ and success at $j$ with all other trials failed. Here $N$ is the event of no success. These right-hand events for different $j$ are disjoint. For $n$ trials and trim tolerance $\eta$, the normalized no-success cost therefore has limsup at most $C(M,R)(\eta+C_*/n)$. The cutoffs in this prefactor are fixed before choosing $\eta$ and then $n$. To check the use with an enlarged starting radius, condition on the ordinary trial geometries. Keep the existence of the arms from the two starts to their inner trims, and from the exterior ends to the outer trims, with all other trials still failed. There are finitely many endpoint-box and cyclic-order choices. For each choice omit the path demands between the trims. The four sleeve events cost a uniform positive factor in their disjoint supports. In the extension spaces and seam space use the guarded connecting tracks of \cite[Lemma~6.6, proof of (51)]{critical}. The union of source-bit supports for black tracks is disjoint from the union for white tracks, including when a source bit occurs in several sewings. The retained-arm and sleeve events are increasing in the product order favoring the designated color on each support, because overlaps are restricted to the reserved same-color end patches. The five-arm exclusions in the sleeve cores avoid the connector supports. The other trial failures use disjoint coordinates. Harris's inequality on the connector coordinates then costs only a fixed factor and restores the required arms and the four sewings. The retained events use the existence of paths to each trim, with no selection of a particular incoming path. These steps involve exactly the same trial supports and conditional crossing lower bounds for an enlarged microscopic start below them. No local annotation or incidence data enters the trial modification.

Choose $M$ first, then the protection radius, tolerances and number of trials. Only then take $h$ below all trials, and take the mesh to zero with $h$ fixed. Exchange the insides at the first successful protected trial in a fixed order. The success test requires the four sewings of the two insides with the two outsides, and is independent of the central instructions. At that trial exchanging permutes the sewings, at smaller trials it permutes the entire sources, and at larger ones it changes neither local restriction. Protection is unchanged. Exchanging independent inside restrictions and their annotations is therefore a measure-preserving involution on the successful protected set. Each resulting crossing table uses the same exterior function of one joining bit, by \cite[Lemma~6.5]{critical}. The necessary event $E$ itself need not be invariant. The bad parts are bounded on each side by the relative estimates just given. We use $o_{\rm ord}$ for an error whose ratio to its displayed scale tends to zero in $\lim_{h\downarrow0}\limsup_{\e\downarrow0}$, uniformly on the specified separated compact sets.

\subsection{Absence throughout a history}

On a screened four-run cycle the interior connection bit for the states $0,\absent,1$ is monotone in that order. Adding a black nucleus expands the black set relative to absence, and adding a white one shrinks it. The cycle and its collar are unchanged, so the same comparison applies to joining its black runs through the disk. With closed cells, one can cut at the unchanged cycle stars and use the common contacts there. Each run already connects all its contacts, and the white join is complementary to the black join by planar duality. A nonconstant interior map thus has the form $(0,b,1)$ for a single $b\in\{0,1\}$. This same $b$ represents absence in all entries of the history, with any choice at the other centers.

The add-one comparison always uses the same ordinary background, with the distinguished nucleus removed. Inserting its actual color and comparing with the empty setting gives the deletion difference with the sign reversed. In particular, for an indicator at a fixed position $x$, write $I_0,I_\absent,I_1$ for the three answers. The identities
\[
 I_0\le I_\absent\le I_1,\qquad
 \frac12\bigl(|I_0-I_\absent|+|I_1-I_\absent|\bigr)
                    =\frac12(I_1-I_0)
\]
give the fair one-insertion and one-deletion rates by Mecke. The equality is for one response averaged over a fair mark. A history with several observations instead uses the common absence bit supplied by the screened cycle.

Use the centered unit square as the exterior reference for the absence comparison. Write $S_b$ for the probability that its Palm response at the center is $(0,b,1)$, $S=S_0+S_1$ and $D_h^*$ for its forced-square difference. By the quarter-turn and color exchange, $S_0=S_1=S/2$. The complementary crossing under this symmetry uses almost sure general position, both with and without the Palm point. In the closed-cell convention one can first use the open complementary crossing from \cite[Lemma~2.2]{critical}. At a trivalent vertex any two cells of the same color share an edge, and boundary contacts are transverse almost surely, away from polygon corners. A closed complementary-color crossing can then be displaced into the relative open set. Thus exactly one of the two opposed crossing events holds. The critical inputs give $D_h^*\ge cA(h,1)$ for small fixed $h$ by Lemma~6.1, and $S\asymp\alpha_\e$ by the site-to-square comparison (43) and this lower bound. For the latter, apply (43) with a unit-square site and rectangle reference, choosing $h$ small enough that the error is smaller than the lower bound from the unit-square forced response times $S_C\asymp\alpha_\e$.

Let $K_*(w)$ be a signed tested kernel at $k$ separated sites with a centered ternary history weight $w$ at the selected site. Let $K(w')$ be the corresponding binary site kernel and $K_h(w')$ the version with a forced square at that site, keeping the other instructions. Write $\pi_b$ for replacing each occurrence of $\absent$ by $b$, and $\Pi w=\frac12\sum_b(\pi_b)_*w$. Applying the exchange above with the fixed-square reference gives
\begin{subequations}\label{eq:absence}
\begin{align}
 D_h^* K_*(w)&=\sum_b S_b K_h((\pi_b)_*w)
                 +o_{\rm ord}(\alpha_\e^k A(h,1)),\\
 D_h^* K(\Pi w)&=S K_h(\Pi w)
                 +o_{\rm ord}(\alpha_\e^k A(h,1)).
\end{align}
\end{subequations}
To see the first equality, fix the other histories and let $f$ and $g$ be the two exterior functions of the supplied history and reference bit. Write $a_{\rm site}$ and $a_{\rm sq}$ for the indicators of nonconstant interior maps. Before the swap the product of the two centered responses is
\[
 a_{\rm site}a_{\rm sq}\,[g(1)-g(0)]\!
                   \int f(\pi_b h')\,w(\rd h').
\]
The product is zero if either interior map is constant. Otherwise the site map is $(0,b,1)$ and the square map sends the two forced colors to their own bits. After the swap the site map is read by the reference. Recording reference type $b$ retains its binary difference multiplied by the indicator of that type, while the square in the tested exterior carries $(\pi_b)_*w$. The exterior factor $g(1)-g(0)$ remains in both products. The same argument with the binary weight $\Pi w$ gives the second equality. Protection makes the spectator answers independent of the interior source for every setting of the other histories. On either discarded complement centering requires a site probe, a square probe and one disjoint probe for each other site. Use $S_b=S/2$, subtract the two equalities and divide by $D_h^*\ge cA(h,1)$. The tested difference does not depend on $h$, so the ordered error gives $K_*(w)=K(\Pi w)+o(\alpha_\e^k)$. Iteration at fixed degree replaces all absence settings. For balanced fair turnover a single four-run cycle also suffices, as described below.

\section{Paths of redraws, births and deaths}
\label{sec:histories}

Fix a finite test vector and $T$. For nonmoving models restrict updates to a fixed box $B$ containing the tests with margin and keep the original process outside. A finite occupancy cover of initial survivors, of intensity at least a fixed multiple of $m$, makes this change invisible throughout $[0,T]$ except with probability $C\exp[-c/\e^2]$. One can use permanent white nuclei for black-only turnover. The triangular restriction is deterministic. This localization is used by coupling, without perturbing a geometry indicator.

For $x\in B$, let $H_x$ be the law of an initial nucleus's bit and occupancy history plus the intensity measure of immigrant histories in units of $m\,\rd x$. Let $H_0$ be the static fair law and $h_*$ the all-absent history. The exactly centered measure
\[
                     W_x=H_x-H_0-(H_x(1)-1)\delta_{h_*}
\]
gives the expectation of any bounded path test $\Phi$ in the box as
\begin{equation}
 \sum_{k\ge0}\frac{m^k}{k!}\int_{B^k}
 \E_0\int \Phi\big(\omega+\{(x_i,h_i)\}_{i=1}^k\big)
                    \prod_i W_{x_i}(\rd h_i)\,\rd\mathbf x .
 \label{eq:expansion}
\end{equation}
Indeed, expanding the finite-intensity Poisson law about the frozen law gives the iterated add-one differences against $H_x-H_0$. In these differences omitting a point is inserting $h_*$. Expanding the differences gives \eqref{eq:expansion}, absolutely at fixed mesh. Equivalently this is the finite-measure perturbation identity of \cite[Theorem~6.1, (6.3)]{last}. On the lattice use the product expansion over distinct updated sites with $m\sigma$ in place of $m\,\rd x$.

At fixed ordinary configuration, if some site has no witness anywhere in the instantaneous table, centering at that site annihilates the signed integral. Its absolute value is bounded by $\|\Phi\|_\infty\one_{U_k}\prod_i\|W_{x_i}\|_{\tv}$ before ordinary bits are averaged. The same argument applies to tests retaining marks of visible changes. An invisible proposed event supplies no mark, and events at distinct sites have no time ties. All histories outside the selected sites are static. Uniformly in location in the box, $W_x=rw_x+O_{\tv}(r^2)$ with a centered remainder. This follows by expanding the initial survival law and bounding the probability of two or more events at one initial particle and later events at immigrants. All intensities are bounded by constants times $r$ per particle, including time-dependent profiles. A telescoping product in \eqref{eq:expansion} and \eqref{eq:forest} bound the error over the full series by $O_T(r)$, since $\sum_{k\ge1}k C_T^k k^{-(1-g/2)k}<\infty$.

At time $u$ write $[ij]$ for the path taking $i$ before $u$ and $j$ from $u$ onward. The first-order time densities for redraw, death and fair birth, with their profile factors suppressed, are
\begin{align*}
 C_0&=\tfrac14([01]+[10]-[00]-[11]),\\
 D_0&=\tfrac12([0\absent]+[1\absent]-[00]-[11]),\\
 B_0&=\tfrac12([\absent0]+[\absent1]-2[\absent\absent]).
\end{align*}
For black-only turnover the sum is
$D_B+B_B=\tfrac12([1\absent]-[11]+[\absent1]-[\absent\absent])$.
For clarity, four times the resulting mass vectors after substitution are as follows, in order $(01,10,00,11)$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
& $\pi_0$ & $\pi_1$ & $\Pi$\\
\midrule
Redraw & $(1,1,-1,-1)$ & $(1,1,-1,-1)$ & $(1,1,-1,-1)$\\
Death & $(0,2,0,-2)$ & $(2,0,-2,0)$ & $(1,1,-1,-1)$\\
Birth & $(2,0,-2,0)$ & $(0,2,0,-2)$ & $(1,1,-1,-1)$\\
Black turnover & $(2,2,-2,-2)$ & $(0,0,0,0)$ & $(1,1,-1,-1)$\\
\bottomrule
\end{tabular}
\end{center}
White turnover interchanges the first two columns of black turnover. In particular $(\pi_b)_*(D_0+B_0)=2C_0$ for either $b$. For balanced fair turnover, the single-cycle implication with its five-arm error as in Section~\ref{sec:spectra} already suffices for replacement at separated sites. One-sided and selective operations use the averaging in \eqref{eq:absence}.

For the paired calculation with common uncolored histories, sample the hidden marks of each replica independently conditional on those histories. Each redraw mark is a fresh fair bit independent of earlier marks, and an immigrant has a fresh fair bit in each replica. A death removes both replicas' marks from that track. Thus the replicas can share event times, particle identities and occupancies while still having independent mark sequences given those data. A common event has first-order weight of order $r$. For its joint signed first-order weight $w$, subtract $w_1\otimes H_0^{(2)}+H_0^{(1)}\otimes w_2$, using the signed marginals and the fair \emph{present} static law of the other label. The remainder has both marginals zero. It gives zero on the instantaneous tables if either label is insensitive to the selected site throughout its table, because the entire marked-list test then depends only on the other label's settings at that site. On separated interiors pay $C_R\alpha_\e^{k-1}$ at the other locations. At the selected site use one label up to $l/C$ and two labels on the common geometry from $Cl$ to $R$ with disjoint buffers. The upper bound for the outer cost is the second moment of the conditional arm probability. Multiplying by the inner cost and using quasi-multiplicativity bounds the combined cost by $C_R\alpha_\e A(l,R)+o_\e(\alpha_\e)$ for fixed $l$. Sending $l$ to zero after the mesh makes this error vanish. Remove the strips by \eqref{eq:forest}. Each retained weight has one active label, so it can use the protected exchange of Section~\ref{sec:exchange}.

\subsection{Identification of path measures}

Truncate the series at fixed degree. Sort the event times in each term and specify the finite choices of type, label and instantaneous vector word. At degree $k$ each word has $k+1$ entries, including possible repetitions. The constant histories in the signed weights are included. Equation~\eqref{eq:absence}, the strip bound in \eqref{eq:forest} and the normalized binary kernel limit identify each limiting coefficient, with the rates in the table. For a step profile, split each location among its polygonal pieces and include their edges in the excluded strip. The ordered time simplex then carries just bounded measurable factors of time multiplying the spatial coefficients. Dominated convergence gives convergence in $L^1$ there. Push the word and times to a path, erasing precisely consecutive repetitions. Total variation contracts under this map. The omitted tail is bounded by \eqref{eq:forest} before expanding into words, so no factor from their number affects summability. Uniform approximation of profiles on the box costs at most a constant times their uniform error by telescoping the centered weights. The zero-degree term is covered by \cite[Proposition~4.5]{critical}. This proves the finite-vector total variation conclusions, and proves the same statement for the corresponding triangular redraw laws, with the common limit in each comparison. The paths have no fixed-time jumps, since event-time distributions at fixed truncation are absolutely continuous and the remaining variation tends to zero.

For visible marks retain the location of each proposed event and its type when the word changes there. Regard the lists as a disjoint union over the list length and discrete word, with the ordinary topology on ordered times and locations. Use bounded continuous list tests and the separated-location limits, followed by the strip and degree bounds. This proves weak convergence and identifies the untyped limit with the triangular list. In the limiting signed expansion the density of each degree term for the untyped word, locations and times contains a factor $a+d+b$ at each proposed event. To reconstruct the typed term, multiply the density by the type probabilities at visible events. This follows by summing the profiles over all types at invisible events and keeping the chosen profile at every visible event, since the three pushed-forward binary weights agree. The rule is the same across degrees and invisible events, so it holds after pushing the terms to lists and summing the absolutely convergent series. The visible coordinates have no mass at zero total profile. For uniform limits put $p=a+d+b$. Where $p<\delta$, the limiting absolute series for lists with a visible event there is $O_T(\delta)$, also for approximating profiles with total rate within $\delta$ of $p$. Indeed, distinguish one such event in a term of degree $k$. Its rate factor is at most $2\delta$, and the extra $k$ choices are summable by \eqref{eq:forest}. On $p\ge\delta$ the type probabilities converge uniformly. The uniform approximation bound followed by $\delta\downarrow0$ thus gives the same rule for the limiting profiles. Two visible events separated by a distinct intermediate vector remain two entries.

For profiles constant in space, the triangular snapshots have exactly the homogeneous redraw law at the integrated times, since each site's inhomogeneous Poisson clock has that deterministic cumulative rate. The finite-vector path limit has the same finite-time laws as $X$ with that continuous nondecreasing time change. The time-changed paths are càdlàg, so their finite-time laws determine their path law, including when the clock has flat intervals.

For conditioning, take two copies with independent hidden bits given the uncolored history. Their annealed joint limit is the product of the triangular reference laws by the paired reduction. To see the factorization, expand two independent triangular processes. Overlaps of selected sites in their finite-degree terms carry a surplus factor $r$ for each shared location, and are negligible by \eqref{eq:forest}. Their degree-zero static laws factor by Proposition~4.5. The same paired expansion with the positions and types retained applies to the visible lists. Thus the first and second moments of any conditional bounded continuous path expectation converge to its deterministic limit and its square. A countable convergence-determining class and the subsequence criterion give weak convergence of the conditional laws in probability. The color-selective histories are used only annealed.

For redraws conditioned on the geometry alone, expand over its actual sites, leaving the times unobserved. Each spatial coefficient of a fixed truncated word, for fixed step-profile pieces, has variance tending to zero. In its second moment use two independent bit tables on the same sites. If the tuples overlap in $j>0$ sites, Mecke gives $2k-j$ distinct insertions, with surplus factor $r^j$ bounded using \eqref{eq:forest}. The disjoint term tends to the square of the deterministic coefficient by the paired binary limit and negligible triangular overlaps. Hence each spatial coefficient converges in mean absolute value. Integration on the simplex gives convergence in mean total variation for the truncations. Averaging the conditional absolute tail by Mecke and \eqref{eq:forest} and then taking uniform profile approximations proves the claim. When rings are revealed the conditional first visible jump has support in the countable set of ring times. The reference has positive probability of a visible jump for the square at positive homogeneous speed, as also follows from its correlation derivative below.

\subsection{The full vector and its projection}
\label{sec:projection}

The finite-vector limits are consistent under joint coordinate projection and restriction to integer horizons. The absence of deterministic jumps ensures continuity of these time restrictions at the limits. On the resulting countable vector of paths, the state tail is bounded by $2^{-j}$ after truncating to $j$ coordinates. This gives right continuity and left limits in $\mathcal V$. Padding each truncated path by zero costs at most $2^{-j}$ in $\J$ with the identity time change. For the two truncated laws, joint $J_1$ convergence supplies one time change for their first $j$ coordinates, which can be used on the full vectors with at most the same tail cost. This gives full path convergence, including the paired and conditional conclusions.

For the projection use the closure of the graph of genuine closed-set crossing states in the product of the bit space and Schramm--Smirnov space $\mathcal H$ \cite{ss}. A genuine closed set gives a closed hereditary family, by Hausdorff subsequences of compact connected crossing witnesses. For a pair $(v,H)$ in the graph closure, $v_Q=1$ implies $Q\in H$. If $Q$ is a tested quad strictly easier than some $Q'\in H$, an open hit neighborhood of $Q'$ forces $v_Q=1$. Each quad is approximable from strictly easier rational polygon quads. One uses an extended square chart, widens the transverse sides and shortens between the targets, then approximates polygonally inside the resulting margins. The quad order and these hit neighborhoods are those of \cite[\S\S2.1--2.2 and the uniqueness argument of Lemma~7.4]{gps}. Hence $H$ is the closure of the positive tested quads. Compactness \cite[Theorem~2.4]{gps} gives a unique uniformly continuous projection from the closed graph domain. The limits stay in this domain by closedness and $\J$ convergence. Applying the projection with the same time changes proves the path convergence in quad space.

The triangular rate of \cite[Definition~1.3]{gps} is $r_{\rm GPS}=\e^2/A_4^\triangle(\e,1)$. Quasi-multiplicativity over the bounded ratio $b_\e/\e$, together with \eqref{eq:arms}, bounds $r^\triangle/r_{\rm GPS}$ away from zero and infinity. Along any subsequence where the ratio tends to $a$, the triangular $J_1$ limit in \cite[Theorem~1.8]{gps} identifies the projected process at speed $a$. The deterministic rescalings tending to $a$ preserve the path limit on horizons whose endpoints are continuity times. One can use bounded domains for this identification. Each finite family of tests compactly contained in such a domain has the full-plane triangular law for small enough mesh, because only hexagons within mesh distance of those tests are involved.

At deterministic times the bits coincide almost surely with evaluations of the projected state. In fact, for a tested quad $Q$ and a slightly easier rational polygon quad $Q^-$ obtained by a small deformation, the graph gives $v_Q\le \one_{\{Q\in H\}}\le v_{Q^-}$. The difference of the critical expected bits goes to zero as $Q^-$ approaches $Q$, by critical continuity \cite[Proposition~4.5]{critical}. This identifies all countably many bits at any fixed set of deterministic observation times. Hence the homogeneous reference inherits stationarity, reversibility and the Markov property from the quad-space law \cite[Theorem~1.9]{gps}. For an exhaustion by bounded domains the present restriction to each domain is measurable in the complete present and determines its own transitions. For a fixed future cylinder use conditional expectations given the increasing bounded-domain histories. Once the domain contains the cylinder, those expectations depend only on the present restriction there. Their martingale limit is the conditional expectation given the full history and is measurable in the full present. The complete state is needed in this argument.

For uniqueness of the time multiple, $f=2I_{Q_*}-1$ on the triangular lattice satisfies
\[
        \left.\frac{\rd}{\rd t}\E[f(0)f(t)]\right|_{t=0}
                =-r^\triangle\sum_S |S|\widehat f(S)^2=-1
\]
at rate $r^\triangle$, by the flip identity for the Walsh basis. For the sign $f$, its scaled redraw generator has value $r^\triangle f N_*$ pointwise. Thus its squared norm is $(r^\triangle)^2\E N_*^2=O(1)$ by the one- and two-site bounds of Lemma~\ref{lem:forest}, using the usual pivotal witnesses at two distinct lattice sites. The scalar bound $0\le e^{-u}-1+u\le u^2/2$ gives a uniform $O(t^2)$ remainder. The limiting correlation therefore has right derivative $-1$. If two subsequential constants $a,b>0$ yield the same square correlation, that correlation $C$ satisfies $C(t)=C((b/a)t)$. Its right derivative at zero forces $a=b$. This characterizes the normalization without requiring a numerical amplitude. The derivative also gives positive probability of a visible square jump on a positive time interval.

\section{Reversible comparisons and spread-out relocation}
\label{sec:spread}

\subsection{Poisson operators}

Write $\mu=m\,\rd x\,\nu$, where $\nu$ is the law of one or two fair bits, and let $N=d\Gamma(I)$ be the Poisson number operator. Here $d\Gamma(H)$ acts on the $n$th chaos by $\sum_{i=1}^n H_i$, with $H_i$ acting on the $i$th copy of $L^2(\mu)$. A color-dependent active subspace is incorporated by its one-particle projection. For $F=\sum_{n\ge0}I_n(f_n)$ the norm weights are $n!$. Write $\nabla_z F=F(\omega+\delta_z)-F(\omega)$ and $\nabla^2_{z,w}F=\nabla_z\nabla_wF$. For bounded self-adjoint $H$,
\begin{align}
 \langle F,d\Gamma(H)F\rangle
   &=\E\langle\nabla F,H\nabla F\rangle,\notag\\
 \|d\Gamma(H)F\|_2^2
   &=\E\langle\nabla F,H^2\nabla F\rangle
      +\E\langle\nabla^2 F,(H\otimes H)\nabla^2 F\rangle .
 \label{eq:dGamma}
\end{align}
The formulas apply when the indicated gradients are square integrable. To check them, the exponential vectors $E_u=\exp[-\mu(u)]\prod_{z\in\omega}(1+u(z))$ have inner product $\exp(\mu(uv))$. The Mecke pairing of $\nabla_zF$ against $v(z)E_u$ is the pairing of $F$ with the derivative of $E_{u+tv}$ at zero. Expanding gives the gradient kernels $(n+1)f_{n+1}(z,\cdot)$ and the corresponding twice iterated kernels. The two terms of the second identity count the equal and distinct slots. Exponential vectors span a dense subspace, by the generating functions on finite partitions and exhaustion. Likewise, independent transport or mark updates with one-particle operator $P$ carry $E_u$ to $E_{Pu}$. Thinning with equilibrium immigration has the same identity with $P$ the survival operator, by multiplication of the two Poisson exponential formulas. Expanding and polarizing gives the tensor actions and hence the asserted generators. See also \cite[Theorems~1.1--1.3]{lp} and \cite[\S2.3]{bpy} for Poisson chaos and the add-one calculus.

For crossing cylinders the one- and two-insertion effects of these gradients are bounded by the indicators $U_1,U_2$. For two distant insertions, use the farther one to bound the joint witness by a void tail, which is integrable over both positions. Thus Lemma~\ref{lem:forest} and \eqref{eq:dGamma} give
\begin{equation}
                        \|r NF\|_2\le C_F .
                        \label{eq:number}
\end{equation}
The analogous lattice color bound follows by Walsh expansion or the one- and two-site influence estimate. To identify the actual jump sums at each fixed mesh, use occupancy covers with at least two ordinary nuclei in each patch of a box around the tests, so deletion of one leaves a cover. These covers can be taken with growing distance and patch size comparable to that distance once the box contains the tests with margin. The first usable box has an exponential tail in the squared radius. With bounded jump lengths only a count in a deterministic enlargement of the successful box can contribute. Polynomial moments of Poisson counts and the exponential tail give square integrability of the absolute jump sums. Immigration uses area instead of count. Pair the actual jump sums with exponential vectors and reverse transitions. The resulting pairings agree with the chaos generators on the vectors, and density gives their identification. In particular for an indicator all nonzero outgoing differences have one sign, so the absolute generator value is the visible outgoing rate.

\subsection{Two steps from semigroups to paths}

Let $P_\e(t)$ be a stationary reversible reference with a complete crossing-state limit that is Markov, and let $R_\e(t)$ be a stationary reversible comparison with the same single-time law. Suppose
\[
                     \|(R_\e(t)-P_\e(t))F_\e\|_2\to0
\]
at fixed $t$ for each crossing cylinder. Write $P(t)$ for the semigroup of the limiting complete state. For bounded cylinders $F,G$ and their microscopic versions,
\begin{align*}
 \|P_\e(t)F_\e-G_\e\|_2^2
 &=\langle F_\e,P_\e(2t)F_\e\rangle
     -2\langle G_\e,P_\e(t)F_\e\rangle+\|G_\e\|_2^2\\
 &\longrightarrow\|P(t)F-G\|_2^2 .
\end{align*}
Here reversibility supplies the time $2t$ expression and Markovianity gives its limiting norm interpretation. Approximate $P(t)F$ in $L^2$ by bounded cylinders, clipping to the bound of $F$. They also approximate $R_\e(t)F_\e$ to the same accuracy in the limit. Starting at the last observation in a product, replace its propagation by such a cylinder, multiply by the previous observation and iterate with contractions. Arbitrarily small approximation errors give all finite-dimensional laws. This uses the full state because a finite crossing vector need not have a Markov semigroup.

Next let $\lambda$ be the outgoing rate of a change of a finite vector, with simultaneous coordinate changes counted once. The mean stationary count on a length-$h$ interval is $h\E\lambda$. For a visible jump from state $\omega$ to state $\omega'$, its reverse is visible as well. Detailed balance therefore gives the post-visible-jump intensity $\lambda(\omega')\,\rd\PP(\omega')$. Conditional on that post-jump state, the expected count at lag $u$ has intensity $(R_\e(u)\lambda)(\omega')$. Compensation bounds the expected number of visible pairs in time order by
\begin{equation}
 \int_0^h(h-u)\langle\lambda,R_\e(u)\lambda\rangle\,\rd u
                          \le \tfrac12 h^2\E\lambda^2 .
 \label{eq:tight}
\end{equation}
The formula follows first with finite restrictions on counted transitions and then by nonnegative limits. With uniform second moments, covering $[0,T]$ by overlapping intervals of length $2h$ gives probability $O_T(h)$ of a pair at distance at most $h$. Endpoint strips have cost $O(h)$. Paths on a finite alphabet with jumps separated from each other and from the endpoints by $h$ lie in a relatively compact set for joint $\J$. Stationary first-moment bounds around each fixed time exclude fixed jumps. For a vector, $\lambda$ is bounded by the sum of the indicator rates, so it suffices to bound the scaled generator on each indicator in $L^2$. This argument works for a finite vector across both labels on shared tracks. Separate coordinate tightness would not control a single time change for a vector whose distinct jumps are approaching each other.

These assertions apply to the full stationary moving processes at each mesh. A bounded box has finitely many initial nuclei and receives finitely many jump landings over a finite time interval almost surely. The latter follows from compensation and area invariance. The initial nonjumpers have positive density at fixed mesh and give an almost surely finite covering radius throughout the interval. This bounds the region of relevant current positions. Successive jumps can enter this region from arbitrary initial positions, and all trajectories are included.

\subsection{A spread-out kernel}

Let $J$ be the identity for all particles active, or the projection onto black particles for selective motion. Let $K$ be the spatial move with its mark transition, equal to zero on the inactive subspace. It is self-adjoint, $JK=KJ=K$ and $\|K\|\le1$. In a paired trajectory comparison the spatial displacement is shared, and fresh bits, if used, are drawn independently between labels. The reversible rate-one motion has generator $L=d\Gamma(J-K)$ and the corresponding stationary turnover has generator $N_J=d\Gamma(J)$. They commute strongly. The spatial density of $K^2$ is bounded by the same $C/d_\e^2$. In \eqref{eq:dGamma} its product of gradients requires two witnesses, each with the other site absent. Equation~\eqref{eq:overlap} gives
\begin{equation}
            r\langle F,d\Gamma(K^2)F\rangle
                            \le C_F(\e/d_\e)^{1+\alpha}.
            \label{eq:k2}
\end{equation}
This estimate applies to both mark transitions and the active projection.

Here is a scalar estimate retaining the full exponent. In joint spectral coordinates let $n$ be the number of active slots, $a=\sum_{i=1}^n\lambda_i$, $b=\sum_{i=1}^n\lambda_i^2$, with $|\lambda_i|\le1$, and $z=tr$. If $|a|\le n/2$, then
$|e^{-z(n-a)}-e^{-zn}|^2\le z^2a^2 e^{-zn}\le zb$,
using $a^2\le nb$ and $u e^{-u}\le1$. If $|a|>n/2$, the squared difference is at most $z|a|\le 2zb$ by the Lipschitz bound and $a^2\le nb$. For $n=0$ the difference is zero. Integrating yields
\begin{equation}
 \|(e^{-trL}-e^{-trN_J})F\|_2^2
              \le 2tr\langle F,d\Gamma(K^2)F\rangle
              \le C_Ft(\e/d_\e)^{1+\alpha}.
 \label{eq:spread}
\end{equation}
Also $0\le L\le 2N_J\le2N$ in these coordinates, so $\|r LF\|_2\le2\|r NF\|_2$. The semigroup and outgoing-rate steps give the two spread-out path laws. For the paired trajectory calculation the reference has common deaths and births with independent hidden colors. Its limit is a product by Section~\ref{sec:histories}. The same conditional second-moment argument gives quenching for the color-blind relocation. The paired argument for fresh marks uses the product color transition at each shared jump.

It follows also that at unscaled elapsed times $u_\e$ for rate-one spread-out motion the unit-square sign is stable if $u_\e/r\to0$ and decorrelates if $u_\e/r\to\infty$. For stability use the first moment of the scaled switch count. For decorrelation take a fixed multiple $Tr$ first, use the path comparison, then send $T$ to infinity using the Euclidean specialization of \cite[Theorem~1.4(i) and Remark~1.5, $\gamma=0$]{ghss}. Autocorrelations are nonincreasing by reversibility. The same argument applies to the black-only row.

There is also a fixed-snapshot estimate directly by Poisson perturbation. At rate $r$, split each active trajectory into its constant segments, keeping only segments meeting one of $k$ observation times in $[0,T]$. Let $\Lambda$ be the intensity of whole trajectories and $\Sigma$ the sum of their individual segment intensities. A Poisson process of segments with intensity $\Sigma$ yields the stationary turnover snapshots. Each initial segment has exponential lifetime of rate $r$, and later starts have time intensity $r$ times the active spatial intensity by area and mark invariance. Their remaining lifetimes are exponential with the same rate. In the selective case the white process is held fixed.

Interpolate between the track and segment laws through the sum of intensities $(1-u)\Lambda+u\Sigma$, viewing segments as tracks that are absent outside their active interval. All one-time marginals are critical. First restrict observations to a fixed enlarged box. The restricted intensities are finite, with total mass at most $C_k m$, because every kept trajectory or segment has an observation in the box. The box error, even after any added trajectory or segment, is exponentially small by a cover of the ordinary background at the observation times. The derivative formula \cite[Theorem~6.1, (6.3)]{last} expresses the derivative of the expectation as the integral against $\Lambda$ of the expected sum of add-segment differences minus the add-trajectory difference. Up to the box error, the integrand cancels if at most one segment can affect the observed vector. The segments have disjoint observation times. For a pair of times $i<j$, trajectories that jump between them have joint area intensity bounded by $mrT\,\rd x\, k_{ij}(x,y)\,\rd y$, where $k_{ij}$ is a mixture of positive powers of the spatial kernel. Both its marginals are bounded by area and it has density at most $C/d_\e^2$. Write $p_i(x)$ for the indicator of an insertion witness of some color at the $i$th observation. For tests bounded by one the derivative is bounded, up to constants depending on $k,T$, by the sum of
\begin{align*}
 rm\,\E\langle p_i,k_{ij}p_j\rangle
 &\le (rm\,\E\|p_i\|_2^2)^{1/2}(rm\,\E\|k_{ij}p_j\|_2^2)^{1/2}\\
 &\le C(\e/d_\e)^{(1+\alpha)/2}.
\end{align*}
The spatial norms use area. The first factor is bounded by the one-site estimate, and the second uses \eqref{eq:overlap} at one time with $k_{ij}^*k_{ij}$, because the two witnesses are evaluated with the other insertion absent. Integrating in $u$ proves a total variation bound on each fixed snapshot list. The outgoing-rate estimate still supplies the joint path tightness.

\section{The cost of a short displacement}
\label{sec:local}

At each of one or two centers $x_i$ the two alternatives are a flip of a specified label or the two endpoints of a move by $\e sU$, carrying the marks. Use $p_i=1$ for a flip and $p_i=s$ for a move. Let $V_i$ require some crossing to differ between these alternatives for some setting of the other annotation. For upper bounds we allow absence of the other annotation. Here is the uniform estimate that recovers the small displacement factor.

Give a center $x$ an independent uniform offset $z\in x+[-\e/2,\e/2]^2$. In an integral over $x$ this permits first fixing $z$ and integrating $x$ uniformly on its small square, with measure $\rd x/\e^2$. Take dyadic $t\ge t_0=C_0\e$ with $C_0$ large. Test a grid of occupied squares of side comparable to $t/100$ out to distance $10t$ about $z$, using only ordinary nuclei. Use the first success. All tests through $t$ are measurable out to $12t$, and the previous failure gives a probability bound $C e^{-c(t/\e)^2}$ for this scale, with constants adjusted at $t_0$. By nearest-point comparison and convexity, all influence of an endpoint is inside the square of radius $t$ and the cut at radius $2t$ has an unchanged collar. Its cells are determined by the points in the enlarged local box and annotations there. Further insertions preserve the occupancy screen.

To handle arbitrary test boundaries, intersect a fixed triangulation of each polygon with the cut, retaining target subsegments. When the cut lies inside a test use just the cut. In each resulting convex piece record the nonempty fragments of closed cells, their pairwise incidences including across pieces, and their contacts with targets. A cell fragment is connected. On the collar the fragments with exterior contacts are unchanged and have identical names. Hence equality of these incidence data and colors implies equality of every crossing answer with the given exterior. This covers incidences consisting of a point as well as contacts of positive length.

At fixed other annotation, box, ordinary process and displacement, vary the midpoint along a line parallel to the displacement. In comparing the endpoints, keep all other data fixed, including the color of the moving point. Each feasibility test is a bounded intersection of linear inequalities in two physical coordinates, whose coefficients have degree at most two in the line parameter. For example a moving-nucleus inequality is a distance comparison after canceling the two squared physical norms. A nonempty bounded intersection has a vertex with two independent active normals, also when it is a segment or a singleton. Enumerate such pairs, testing the determinant, the solution's feasibility and the remaining inequalities by clearing denominators with their signs retained. Thus all predicates use at most $C(1+n)^C$ univariate polynomials of bounded degree for local count $n$. Identically zero polynomials have constant sign data. A difference between the endpoint incidence tables requires a root of one of the remaining polynomials within half the displacement length of the midpoint along the chosen line. These midpoint intervals have total length at most $C(1+n)^C\e s$. The transverse integration length is $O(\e)$, so their area in the small square is at most $C(1+n)^C\e^2s$. The proof is uniform for each deterministic displacement of length at most $\e s$. A flip only requires the occupancy test. Dividing by the offset-square area $\e^2$ first gives a factor $s$ times a count polynomial in the move case. The count has polynomial moments in $t/\e$, and Cauchy--Schwarz against the preceding occupancy failure then gives the normalized local bound
\begin{equation}
                               C p_i e^{-c(t/\e)^2}.
                               \label{eq:local}
\end{equation}
The factor $p_i$ is extracted before Cauchy--Schwarz. For a fixed center away from all boundaries and other annotations, at scales whose enlarged box stays away as well, the same estimate is pointwise. Translate $z$ to zero. The square cut rule is now independent of the offset and has the same ordinary Poisson law for all offsets. The translated midpoint is uniform in the small square, giving the integrated root count above. Exterior tests can use deterministic enlarged buffers centered at $x$ and independent of all data in this local box, including the auxiliary offset.

For one center start the necessary exterior probe beyond $Ct$ and stop at a fixed fraction of the root distance, capped at a fixed small scale. Apply the side transition if needed. The cost by \eqref{eq:arms}, including when the probe is empty, is bounded by
\begin{equation}
       C(t/\e)^g\alpha_\e J_1(z),\qquad
       J_1(z)=1+\sum_{w\in\mathcal R}(|z-w|\vee b_\e)^{-g}.
       \label{eq:outerone}
\end{equation}
The exterior probes use disjoint buffers from the cost \eqref{eq:local}. For a distant location the cut must reach the tested set, which imposes a lower bound on $t$ proportional to its distance. Summing over $t$ and integrating gives
\begin{equation}
                          \int\PP(V_i)\,\rd x_i\le C p_i\alpha_\e .
                          \label{eq:onejump}
\end{equation}
On a strip of width $\rho$ about the test boundaries the right-hand side gains $O_p((\rho+\e)^{1-1/p})$ for $1<p<2/g$, using the $L^p$ bound of $J_1$ on bounded boxes and the offset margin. At the fixed reference midpoint use the pointwise bulk bound up to a fixed small scale, then the bare exponential tail. On $r\le s\le1$, \eqref{eq:arms} absorbs this tail, so $S_M(s)\le Cs\alpha_\e$ and $a_s=O(s)$.

For two centers split inside the expectation, with $t_i$ their first successful radii. If $|z_1-z_2|>C_1\max(t_1,t_2)$ for a sufficiently large constant, the local boxes are disjoint and \eqref{eq:local} multiplies. In the exterior forest at $z_1,z_2$, start each singleton probe outside $Ct_i$, losing at most $C(t_i/\e)^g$ in its bound, also if its life has ended. A merged probe starts beyond a large multiple of the joining distance. The unrelated exterior buffers avoid both local boxes, including for a site that has joined the sink. This follows from the fraction of the death scale used for the outer radius and the separation of the two local radii from the joining distance. All margins allow the offset variation of the actual centers. Applying \eqref{eq:twoforest} to these shortened probes and summing the dyadic radii gives the following separated-box bound. The integral of the joint influence divided by $p_1p_2\alpha_\e^2$ stays bounded, and its restriction to a $\rho$-strip about test boundaries or the diagonal is at most $C_p(\rho+\e)^{1-1/p}+o(1)$. This follows by leaf integration with exponent $gp<2$ as in Lemma~\ref{lem:forest}. At fixed separated centers in the bulk the pointwise variant of the same proof bounds the joint cost by $C p_1p_2\alpha_\e^2$. Requiring either radius to exceed $M_0\e$ in this pointwise estimate makes the relative bound tend to zero as $M_0\to\infty$, up to a vanishing mesh error. For radii reaching a fixed fraction of the separations use the bare exponential bound and $s\ge r$. Outside an enlarged observation box the reach condition makes the corresponding integrated tails vanish after normalization.

For the remaining pairs put $t=\max(t_1,t_2)$. One exterior probe beyond $C_2t$ encloses both local boxes and both annotations. Keep a moving incidence test if there is one. At fixed offsets integrate its midpoint first with the other midpoint fixed and sum the bounded number of its possible annotation settings. Its count polynomial is bounded using the count in a common enlarged box. The previous occupancy failure at the maximizing center depends only on the ordinary geometry, and yields a joint local bound $C\min(p_1,p_2)e^{-c(t/\e)^2}$ by the same Cauchy--Schwarz estimate. The number of smaller levels at each maximum is absorbed in the exponential. The other center has area $O(t^2)$. Use \eqref{eq:outerone} at the maximizing center and the reach condition at large distance, and sum. This gives
\begin{equation}
 \iint \PP(V_1\cap V_2,\ |z_1-z_2|\le C_1\max(t_1,t_2))
                  \,\rd x_1\,\rd x_2
                       \le C\min(p_1,p_2)\e^2\alpha_\e .
 \label{eq:near}
\end{equation}
In particular the normalized loss relative to $p_1p_2\alpha_\e^2$ is $O(r/s)$ in the short-jump regime. Requiring two small incidence factors for overlapping local boxes would give a different bound.

\section{The relative motion comparison and the clock}
\label{sec:motion}

The responses to be compared are $|F-F^x|$ and $(F-F^x)(F-F^y)$, with both differences in the product starting from the same original configuration, including the two annotated particles. The superscript changes only its own instruction. Let $K_{M,Y}$ be the expected product at separated bulk midpoints with a move at $x$ and an instruction $Y$ at $y$, and $K_{i,Y}$ its version with a flip of label $i$ at $x$. For the absolute single response omit $Y$.

In the Mecke integral the two moving endpoints at a center $x$ are $x-v/2$ and $x+v/2$ for a proposed displacement $v=\e sU$. The flip is at the single position $x$. Use the same convention at $y$, with a separate displacement if $Y$ is a move. Conditional on each proposed displacement the substitution from the original position to the midpoint has Jacobian one. Over the full plane it preserves the product area measure for two distinct annotated particles. A spatial restriction on an original endpoint must be carried through the substitution as a restriction on $x-v/2$ or $y-v'/2$. Below we take the same separated compact set in midpoint coordinates for all four Mecke terms. If a fixed polygonal mask on an endpoint is used to trim the integral, it agrees with the midpoint mask off the boundary strip enlarged by at most $\e$, to which the strip estimates apply.

At fixed midpoints sample the unordered endpoint pairs, their fair orientations, and all particle marks independently of the ordinary background. A move uses the same mark at its two endpoints, with both label marks carried in the joint move. A flip uses the initial fair mark and its complement in the specified label. For the two-center difference, $Y$ changes only its own location or label, with the initial endpoint at $x$ kept common to $F$ and $F^y$.

\begin{proposition}[Relative comparison at separated centers]
\label{prop:sharp}
Uniformly on fixed separated compact interiors and for $r\le s\le1$,
\begin{subequations}\label{eq:sharp}
\begin{align}
     K_{M,Y}&=a_s\sum_i K_{i,Y}+o(s p_y\alpha_\e^2),\\
     K_M&=a_s\sum_i K_i+o(s\alpha_\e).
\end{align}
\end{subequations}
Here $p_y=s$ for a move at $y$ and $p_y=1$ for a specified flip.
\end{proposition}

\begin{proof}
For two labels first split the move at $x$ into the sum of the separate-label changes in $F^x$. The original answers $F,F^y$ stay fixed. With at most one detectable label at $x$ this is exact for both responses. If both are detectable, truncate the local radii at $M_0\e$ using Section~\ref{sec:local}, with relative tails tending to zero and the full factors $s$ and $p_y$ retained. Pay $C(M_0)s$ for the local incidence test and keep one active probe from outside this local box to $l/C$. On buffers from $Cl$ to fixed $R$, two labels on the common geometry contribute $CA(l,R)^2$. By quasi-multiplicativity, the two-label cost is at most $C(M_0,R)s\alpha_\e A(l,R)+o_\e(s\alpha_\e)$, before multiplying by $C_R p_y\alpha_\e$ for the other center if present. Choose $M_0$ first and then $l$. This proves the label split at the asserted accuracy.

Fix the resulting active label. Write $K_{M_i,Y}$ for its partial move kernel and $K_{h,Y}$ for replacing its instruction by a fair bit and its flip on a forced square of radius $h$. Let $D_h^0$ be the absolute forced-square response in the centered rectangle reference. In particular $D_h^0\ge cA(h,1)$ by \cite[Lemma~6.1]{critical}. We prove the two comparisons
\begin{subequations}\label{eq:motionexchange}
\begin{align}
 D_h^0 K_{M_i,Y}
     &= S_M(s)K_{h,Y}
          +o_{\rm ord}\big(s p_y\alpha_\e^2 A(h,1)\big),\\
 D_h^0 K_{i,Y}
     &= S_C K_{h,Y}
          +o_{\rm ord}\big(p_y\alpha_\e^2 A(h,1)\big).
\end{align}
\end{subequations}
For the absolute response delete $p_y\alpha_\e$ from these error scales. Each left product uses independent backgrounds for the tested kernel and the reference. In the first line the test starts with the partial move, and the reference with the forced square. After exchanging the two insides the reference reads the move and the test reads the square. In the second line a site flip replaces the move in exactly this construction. The local instructions and their associated marks travel with their insides. Use the same involution of Section~\ref{sec:exchange} for both lines.

On the successful protected set fix the exteriors, the $y$ data at both settings and all interior data except the fair choices of orientation or initial flip bit at $x$. At $y$ the original and changed settings use the same pair of data on the two sides of the exchange. The success and protection predicates do not use the choices at $x$, so their laws are still fair. Each interior supplies a pair of possible bits, in either order. If either pair is constant, its response is zero in the tested exterior and in the reference exterior. Otherwise the starting bit delivered to the tested exterior is fair and the alternative is its complement. Write $H_j(b)$ for the tested exterior answer with $y$ in setting $j$ and supplied bit $b$ at $x$, and $g(b)$ for the reference exterior answer. After averaging the fair choice for the tested response at $x$, the two products have the same value
\begin{equation}
  |g(1)-g(0)|\,\frac12\sum_{b=0}^1
             [H_0(b)-H_0(1-b)][H_0(b)-H_1(b)] .
  \label{eq:orient}
\end{equation}
For the absolute single response the full product is
$|g(1)-g(0)|\,|H_0(1)-H_0(0)|$, which is zero if the reference exterior ignores the supplied bit. Protection makes the spectator label insensitive to the original endpoint, in either $y$ setting. Thus a reversal of either nonconstant pair merely reindexes the average. For a single label, when $T_{ab}$ gives the four complete table entries at $x,y$ for fixed unoriented data and independent fair starting choices, the corresponding tested product has average
\[
 \frac14\sum_{a,b}(T_{ab}-T_{1-a,b})(T_{ab}-T_{a,1-b})
                          =\frac14(T_{00}-T_{01}-T_{10}+T_{11})^2 .
\]
The equality follows by expanding the four products. The common starting state in \eqref{eq:orient} is essential.

It remains to bound each discarded part of the first line of \eqref{eq:motionexchange} relative to $s q_Y\alpha_\e A(h,1)$, where $q_Y=p_y\alpha_\e$ for the product and $q_Y=1$ for the absolute response. On the left a nonzero contribution requires a genuine move in the tested background, a square response in the reference, and a witness at $y$ if present. On the right it requires a genuine move in the reference, a square response in the tested background, and the same kind of witness at $y$. Bound each integral in its own product background with the starts appropriate to that side.

First truncate the local radius for the move at $x$ and the radius at $y$, when present, at $M_0\e$. For either side, at each discarded radius below a fixed fraction of the separation, multiply the local bound \eqref{eq:local} by the necessary costs outside its local support. The moving source costs at most $Cs\alpha_\e$ times its summable radius factors, the other source at most $CA(h,1)$, and the $y$ bound at most $Cq_Y$ times its own radius factors. Their supports are separate in the respective ordinary process restrictions. Summing gives a relative tail bounded by $C_R\sum_{t>M_0\e}(t/\e)^C e^{-c(t/\e)^2}$ over dyadic radii. Above the separation fraction, a bare exponential bound suffices because $s\ge r$ and $\alpha_\e$ and $r$ have power lower bounds, with $h$ fixed in the mesh limit.

With $M_0$ fixed, the necessary local move predicate uses a deterministic box inside the microscopic probe start. It costs at most $C(M_0)s$. The $y$ witness costs at most $C_Rq_Y$ on separate data. Its probe lies outside the $x$ trial disk, and its two endpoint settings stay outside that disk. In the two sources at $x$ the outer tests now start beyond the microscopic box and beyond the forced square, respectively. Remove screen failures above a second radius $M b_\e$ in the microscopic source. Keeping the necessary probe beyond the outermost failure and the probe in the square source gives a relative error at most $C(M_0,R)\delta_{M_0}(M)$, which tends to zero as $M\to\infty$ at fixed $M_0,R$. The square-source screen failures above the square start have vanishing relative cost at each fixed $h$. These estimates use disjoint supports for the incidence predicate, the retained $y$ witness and the remaining probes. They do not require independence between long arms and failed trials.

After fixing both cutoffs, choose the protection radius, trim tolerance and trial count as in Section~\ref{sec:exchange}, absorbing the fixed constants from the local bounds. The retained arm paths begin beyond the two instruction regions and reach the inner trims. Thus the same buffered one-trial comparison applies. The sum over success at exactly one trial bounds the corresponding normalized no-success error by $C(M_0,M,R)(\eta+C_*/n)$ in the ordered limsup, with the protection layout held fixed. Only after the layouts are fixed take $h$ below every trial, and then take the mesh limit for that $h$. The same estimates apply with the move in either source. For the flip identity the local factor at $x$ is one. Both cutoffs serve only to estimate discarded integrals. The successful-set involution uses the symmetric annular predicates with the central choices and their local incidence conditions omitted.

Multiply the second line of \eqref{eq:motionexchange} by $a_s=O(s)$, subtract and divide by $D_h^0\ge cA(h,1)$. The resulting target difference is independent of $h$, so the ordered error gives the uniform mesh little-oh. Sum over active labels to get \eqref{eq:sharp}.
\end{proof}

\subsection{Nondegeneracy and the normalization}

At unscaled rate one, compensation and Mecke give the stationary mean switch count per unit time for the square $I=I_{Q_*}$ as
\begin{equation}
 H_\e(u)=m\int
       \E|I(\omega+(x,i))-I(\omega+(x+\e uU,i))|\,\rd x ,
 \label{eq:count}
\end{equation}
where $i$ is a fair color. The flip version of this formula equals $1/r$. Integrate the single comparison in \eqref{eq:sharp}, using midpoint coordinates and \eqref{eq:onejump} with its strip bound, and then let the strip width go to zero. This gives
\begin{equation}
                 rH_\e(s)=a_s+o(s)\qquad (r\le s\le1).
                 \label{eq:equiv}
\end{equation}

Choose a sufficiently large fixed $R\ge B_0$ in units of mesh length. For the disk of radius $R\e$, put $y=x+R\e U$ and let $A_x$ and $A_y$ indicate that insertion at the corresponding endpoint, with the same transported mark, changes the absent answer in the ordinary background. For indicators the switch between the endpoints equals $A_x+A_y-2A_xA_y$. By the fair-mark identity in Section~\ref{sec:exchange}, $m\int\E A_x\,\rd x=1/(2r)$. Conditional on $U$, translation gives the same integral for $A_y$. When both $A_x$ and $A_y$ equal one, each location has an insertion witness with the other location absent. Use \eqref{eq:overlap} at $d=R\e$ for the joint endpoint measure. This gives
\[
 rH_\e(R)\ge 1-CR^{-1-\alpha}\ge \tfrac12
\]
for $R$ large and mesh small. The argument uses the common transported mark throughout.

Divide the segment $R\e U$ into $n=\lceil R/s\rceil$ equal steps with that same mark and ordinary background. The sum of switch indicators of the steps dominates the endpoint switch, including if some steps cancel each other. Translating $x$ by $jR\e U/n$ for step $j$ conditional on $U$ gives $H_\e(R)\le nH_\e(R/n)$. Since $R/n\in[s/2,s]$, the smaller disk density is bounded by four times the disk density at $s$ on its support. Hence $rH_\e(s)\ge 1/(8n)\ge c_Rs$. The upper bound in \eqref{eq:onejump} and the comparison \eqref{eq:equiv} give $a_s\asymp s$ and $c_\e(s)=2rH_\e(s)+o(s)$ uniformly. A fair redraw has probability $1/2$ to flip, given the current color. At rate $r$ it produces mean switch count $1/2$ per unit time in the reference square, and at rate $r/c_\e(s)$ the actual square switch count tends to $1/2$. This fixes the factor two also in the clock.

The Palm probabilities in \eqref{eq:clock} admit a static Poisson count integral. Restricting to a box of radius $L$ larger than the reference by a fixed factor has truncation error $C\exp[-cL^2/\e^2]$ by the occupancy cover. Conditional on the count, the integral is over independent uniform positions and fair marks, and truncating the count sum costs the Poisson tail.

\subsection{Generator error and the process limit}

Let $A_{\mathrm{fl}}=2D$ be the sum of flip differences over labels and particles. In the square of $(B_s-a_sA_{\mathrm{fl}})F$ separate distinct from repeated nuclei. For two distinct nuclei, Mecke and integration of the proposed displacements give the signed combination
\begin{equation}
 K_{M,M}-a_s\sum_i K_{i,M}
       -a_s\sum_j K_{M,j}+a_s^2\sum_{i,j}K_{i,j}.
 \label{eq:signedsquare}
\end{equation}
Each product uses a common original configuration. The comparisons are on a common midpoint domain as above, averaging the two proposals independently for distinct particles. On a fixed box, first remove a strip of width $\rho$ around test boundaries and around the diagonal of midpoints. On the remaining compact set the first two terms cancel to $o(s^2\alpha_\e^2)$ by \eqref{eq:sharp} with $Y=M$. The last two cancel at the same order by \eqref{eq:sharp} with $Y$ a flip and $a_s=O(s)$. The factor $(rm/s)^2$ yields $o(1)$ on that compact set. On the omitted strips, the separated-box part is bounded in absolute value by $Cs^2\alpha_\e^2((\rho+\e)^{1-1/p}+o(1))$ before scaling, since a flip comes with a coefficient $O(s)$ and a move pays its local factor $s$. On overlapping boxes \eqref{eq:near} costs $O(s\e^2\alpha_\e)$ for two moves. The weighted mixed terms and the weighted flip pair cost at most $O(s^2\e^2\alpha_\e)$. Thus the scaled overlap bound is $O(r/s)$, since $m\e^2=1$ and $mr\alpha_\e\asymp1$. Outside the fixed enlarged box the reach tails vanish after normalization.

The repeated-nucleus term has a single Mecke factor $m$. Let $b$ be the jump difference at that nucleus averaged over its proposed displacement and $a$ its sum of flip differences. Use $|b-a_s a|^2\le2|b|^2+2a_s^2|a|^2$, Jensen for the jump, and bound each squared difference by a constant times the corresponding change indicator. By \eqref{eq:onejump} the scaled diagonal costs
\[
                    C_F(r/s)^2m(s\alpha_\e+s^2\alpha_\e)
                               =O_F(r/s).
\]
This includes different labels at the same nucleus. Taking strip widths and the relative tolerances before the mesh limsup proves the uniform estimate \eqref{eq:genmain}.

Spatial disk convolution acts identically on the mark coordinates, so the Poisson generators $B_s$ and $D$ commute strongly by their tensor actions. In their common spectral coordinates the scalar exponential is Lipschitz on the positive half-line. Thus
\begin{equation}
 \|(e^{-trB_s/c_\e(s)}-e^{-trD})F\|_2
        \le t\|(r B_s/c_\e(s)-rD)F\|_2=o(1)
 \label{eq:shortsemi}
\end{equation}
when $r/s\to0$. The rate-scaled generator is bounded in $L^2$ on each indicator by \eqref{eq:genmain}, the comparability of $c_\e(s)$ with $s$, and the color bound from \eqref{eq:number}. Apply the two path transfer steps of Section~\ref{sec:spread}. For shared trajectories use the two-label generator comparison. Its reference uses independent redraws on common geometry and has two independent limiting copies by Section~\ref{sec:histories}. The conditional second-moment argument and the full-vector projection complete Theorem~\ref{th:short}. The asymptotically equivalent clock changes scaled times by a factor tending to one, which preserves the estimates and the path limit. At $s$ of order $r$, the bound \eqref{eq:genmain} permits order-one scaled errors and leaves this regime open.

\section{Brownian motion observed twice}
\label{sec:brownian}

For a deterministic displacement $v$ with $|v|\le\e$, the directional form of \eqref{eq:onejump} bounds its integrated probability of a change by $C_V\alpha_\e |v|/\e$. For longer $v$, subdivide the segment and translate each integral as in the clock lower bound, obtaining the same bound. Assign each particle its independent Gaussian endpoint displacement $v\sim N(0,tI_2)$ and an independent uniform auxiliary jump time in $[0,1]$. At each fixed auxiliary time, the other particles are an ordinary marked Poisson process by independent thinning and translation. Throughout the first half a stationary cover can be supplied by particles whose auxiliary times are late, and throughout the second half by already moved particles with early times. Both sets of endpoints are locally finite. The interpolation therefore has finitely many relevant changes on every sample with a finite covering radius, almost surely. Mecke on the displacement and time marks and a union bound give
\[
       \PP(V_0\ne V_t)
          \le C_V m\alpha_\e\E|v|/\e
          \le C'_V\sqrt t/(\e r).
\]
This argument uses the endpoint coupling.

For the second regime, let $\mathcal L$ be the positive Brownian generator on marked configurations. On each Poisson chaos apply Fourier transform in the spatial slots. The two multipliers for $\mathcal L$ and $B_s$ are respectively
\[
      \sum_j |\xi_j|^2/2,qquad
      \sum_j(1-\E\cos(\e sU\cdot\xi_j)).
\]
The independent transport identity from Section~\ref{sec:spread} applies to the heat semigroup. Since $1-\cos x\le x^2/2$ and $\E UU^{\mathsf T}=I_2/4$, the second multiplier is bounded by $\e^2s^2/4$ times the first, in the same spectral coordinates. This permits comparison of exponentials on all $L^2$ cylinders.

Suppose $L_\e=t_\e/(\e r)^2\to\infty$. Set $s_\e=\min(1,r\sqrt{L_\e})$. Then $s_\e/r=\min(1/r,\sqrt{L_\e})\to\infty$ and $s_\e/(rL_\e)\le 1/\sqrt{L_\e}\to0$. Since $c_\e(s_\e)\ge cs_\e$, the ratio $Tr\e^2s_\e^2/(4c_\e(s_\e)t_\e)$ is bounded by a constant times $T s_\e/(rL_\e)$. For each fixed $T>0$ this is eventually at most one. Consequently, for a single-time cylinder $F$,
\begin{equation}
 0\le\langle F,e^{-t_\e\mathcal L}F\rangle
     \le\langle F,e^{-TrB_{s_\e}/c_\e(s_\e)}F\rangle .
 \label{eq:heat}
\end{equation}
The bound also holds for two labels on the same Brownian trajectories. Send the mesh to zero at fixed $T$ using \eqref{eq:shortsemi}, then send $T$ to infinity. The Euclidean reference mixes on bounded-domain tests by \cite[Theorem~1.4(i) and Remark~1.5 at $\gamma=0$]{ghss}, with the deterministic time multiple of Section~\ref{sec:projection}. Products of independent copies also mix. Thus the upper bound vanishes in these successive limits for a cylinder with zero limiting mean. The positive-semigroup Cauchy--Schwarz inequality also makes a mixed correlation tend to zero when one factor has zero limiting mean and the other is bounded in $L^2$.

If $t_\e/(\e r)^2\to0$, the stability bound gives $\E[\PP(V_0\ne V_{t_\e}\mid\text{trajectories})]\to0$. The initial conditional marginal is the fair coloring of the initial geometry and converges in probability by \cite[Proposition~4.5]{critical}. This gives the diagonal law. If $t_\e/(\e r)^2\to\infty$, take $F$ centered by its limiting mean and an arbitrary bounded $G$. The second moment of the conditional expectation of $F(0)G(t_\e)$ uses two independent fair mark assignments conditional on the same uncolored tracks, each carried for the entire track. By the paired endpoint semigroup that moment is
\[
 \big\langle F^{(1)}F^{(2)},e^{-t_\e\mathcal L}
                             G^{(1)}G^{(2)}\big\rangle .
\]
The first cylinder has zero limiting mean by the static paired limit, so this tends to zero by \eqref{eq:heat} and positivity. The uncentered final conditional marginal converges to its static critical limit by stationarity of the geometry and independence of the hidden marks. Apply the second-moment estimate to centered atom indicators and to final atom indicators, then sum over the finite alphabet to obtain conditional total variation convergence in probability. The unit-square sign has mean zero by quarter-turn and color symmetry. These proofs apply to the two regimes of Theorem~\ref{th:brown}.

The spread-out comparison alone gives a weaker Brownian implication. For fixed large $R$ use disk radius $R\e$ at time $Tr$ and the Fourier bound with coefficient $(R\e)^2/4$. If $t_\e/(\e^2r)\to\infty$, eventually the Brownian correlation is at most the disk-jump correlation. Estimate \eqref{eq:spread} bounds its difference from turnover at time $Tr$ by $C_F\sqrt T\,R^{-(1+\alpha)/2}$. First choose $T$ for turnover mixing, then $R$ for this error, both fixed before the mesh limit. Thus this route reaches $t_\e\gg\e^2r$. The relative short-move comparison reaches the smaller Brownian scale in Theorem~\ref{th:brown}.

\subsection{A direct conditioning estimate for finite observations}

There is also a trajectory-space reduction that works for arbitrary separations of a fixed number of observation times. In the color-blind independent-particle models here with homogeneous Poisson marginal intensities $m_j$ comparable to $m$, the uncolored histories form a Poisson process of tracks of intensity $\Lambda$, with all rings included when relevant. For a bounded function $\Phi$ of $k$ snapshots let $Z$ be its conditional expectation given the tracks. Adding one track can keep all old hidden bits the same. At observation $j$ let $p_j(x)$ be the conditional probability over the ordinary bits that one insertion at $x$, of some color, can affect the tested crossings there. An absent track at that time contributes zero. The Poisson Poincar\'e inequality \cite[(1.8)]{lp} on trajectory space gives
\begin{equation}
 \operatorname{Var}Z\le 4k\|\Phi\|_\infty^2
          \sum_{j=1}^k m_j\int\E[p_j(x)^2] \,\rd x .
 \label{eq:poincare}
\end{equation}
Indeed bound the conditional add-track difference by the sum of its one-time witness probabilities, square and integrate its time marginals against $\Lambda$.

To bound the right side at a shrinking radius, use the uniform arm and screen estimates of Section~\ref{sec:inputs}. At inner radius $a=\e^\gamma\gg\e$ a screen confines the insertion response to a disk of radius $Ca$. At distance $u>Ca$ to the nearest root, capped at a fixed small scale, use bulk or bulk-to-side arms from order $a$ to a small fraction of $u$. Also retain a one-arm test from order $u$ about the root up to a fixed outer radius, with disjoint buffers, by tracing the changed crossing toward the distant target. When $u=O(a)$ use the one-arm test alone. In the region at the capped distance use the bulk or side probe to fixed outer radius. Squaring the conditional witness probability uses two independent color tables on the same geometry. Independence of the two spatial buffers factors the second moments of their conditional costs. By \eqref{eq:arms} and the one-arm power estimate, the resulting root-mean-square bound at $u>Ca$ is $C(a/u)^{1+\alpha}u^{\beta_0}$ for some $\beta_0>0$, and $Ca^{\beta_0}$ at $u=O(a)$. Use Cauchy--Schwarz on the finite sum for a union of tests. With area $O(u^2)$ on dyadic shells, each term of the sum in \eqref{eq:poincare} is bounded by
\[
 C\e^{-2}a^2\left[a^{2\alpha}+a^{2\beta_0}
       +\sum_{a\lesssim u\lesssim1}(a/u)^{2\alpha}u^{2\beta_0}\right]
       +o(1).
\]
Screen errors on a fixed box are exponentially small in $(a/\e)^2$ after the polynomial intensity factor, and the far exterior has the distant-cell void tail. The bracket is bounded by $C(1+|\log a|)a^{2\min(\alpha,\beta_0)}$. Take $1/(1+\min(\alpha,\beta_0))<\gamma<1$ to make the displayed bound vanish. Intensities comparable to $m$ change the mesh here by only a bounded factor.

It follows that the annealed snapshot limits of homogeneous color-blind dynamics already imply convergence in probability of the corresponding conditional snapshot laws. This also gives the conditional Brownian laws directly from their annealed versions. For a jump path law with annealed joint tightness and no deterministic jumps, two conditionally independent copies are tight in the product of the path spaces. Their joint finite-time laws factor by \eqref{eq:poincare}. The product finite-time law identifies the paired limit, giving conditional weak convergence in probability. The outgoing-rate argument or another joint tightness proof is still needed to use this deduction for paths.

\section{Spatial spectral measures}
\label{sec:spectra}

Take the Poisson chaos sample with probabilities $n!|f_n|^2\,\rd\mu^n/\E F^2$, including the empty sample of degree zero. To resolve marks in the Walsh basis first transform the kernels in each mark variable into the orthonormal basis $1,2i-1$, then square and use counting measure on the two indices. A redraw exposure $u(x)$ multiplies the nonconstant mark direction by $\exp[-u(x)]$. A turnover exposure $v(x)$ multiplies both directions by $\exp[-v(x)]$. These facts and the tensor identity give the normalized correlation for combined exposures as the joint Laplace functional
\[
                             \E_{\spec}\exp[-C_m(u)-P(v)].
\]
Conditional Walsh Parseval for $v=0$ gives the identical correlation averaged over geometry, with weight $\E[F^2\mid\eta]/\E F^2$ on the conditional color spectral law. Matching these Laplace functionals proves the assertion about the marginal law.

For nonnegative compact continuous $h,j$ take $u=rh$, $v=rj$ over unit time. The history comparison of Section~\ref{sec:histories} sends this to the triangular normalized Walsh Laplace functional with profile $h+2j$. Bounded first moments after scaling follow from the flip identity or \eqref{eq:dGamma} and Lemma~\ref{lem:forest}, with the same distant-cell tail. These give tightness of the random finite measures in the weak topology, by total mass control and spatial tail control. More explicitly, the expected scaled mass outside an enlarged fixed observation box tends to zero by the void-tail gradient estimate, in both models. For $j=0$ uniqueness of Laplace functionals of finite measures identifies the triangular limit $S_F$, and the joint functional then identifies $(S_F,2S_F)$. For the color law conditional on geometry, use the conditional path comparison for the two endpoints and the static norm limit. Its denominator converges in probability to the positive limiting norm. Define the spectral law arbitrarily on exceptional environments of zero norm. A countable determining family of Laplace tests, including the constant exposure, and the same first-moment tightness give weak convergence in probability. Equivalently one may take an almost surely convergent further subsequence for those Laplace tests and for the vanishing mass tails, then apply the Laplace criterion.

In the alternative normalized basis of actual colors, separate black and white turnover exposures multiply the corresponding slots. Their profiles add in the limiting triangular redraw comparison, by the two selective identities of Section~\ref{sec:histories} and linearity of centered first-order weights. The same Laplace convergence proves the joint limit $(S_F,S_F)$ in that basis.

To prove \eqref{eq:spectralclaim}, let $R$ be the mark interchange on the one-particle Hilbert space. Its Walsh eigenvalues are $1,-1$. For deterministic real $|h|\le1$, the second identity of \eqref{eq:dGamma} with $H=hR$ gives
\begin{align}
 \E F^2\,\E_{\spec}\big|r(P-2C_m)(h)\big|^2
   &=r^2\E\|h\nabla F\|^2\notag\\
   &\quad+r^2\E\int h(x)h(y)
        \nabla^2_{z,w}F\,\nabla^2_{\bar z,\bar w}F
                                      \,\rd\mu(z)\,\rd\mu(w).
 \label{eq:specsquare}
\end{align}
Here a bar flips the color of an inserted point. A second add-one difference uses the four settings with both insertions, either alone and both absent. This is distinct from a pair of color flips. The first term is $O_F(r)$ by the one-insertion witness bound. For the second term, a nonzero mixed difference requires a witness at both sites among the ternary settings. By \eqref{eq:forest} the pairs within $\e^\delta$ of one another or within that distance of a test boundary cost $O_F(\e^{\delta(1-1/p)})$ on the support box after scaling. Set
\[
    \delta=\frac{2-g}{8(g+2)},\qquad
    \beta=\frac{2+g}{4},\qquad
    p=\frac{1+2/g}{2},\qquad
    l=\e^\beta,\qquad R_0=c\e^\delta
\]
with small fixed $c$. At each remaining pair the buffered annuli about $x$ and $y$ are disjoint and away from all test boundaries. All relevant screen errors, even after multiplication by $(mr)^2$, are superpolynomial in $\e$ because $l/\e\to\infty$. A witness at $x$ forces four alternating arms through the core of its agreement annulus. Unless there is also a fifth disjoint arm across this core, those four arms give an enclosing cycle of four color runs. The deterministic argument is that of \cite[proof of Lemma~6.4]{critical}. In each gap between successive alternating arms, the black cluster attached to the black wall must be adjacent to the white cluster attached to the white wall. Otherwise the external white vertex boundary gives a longitudinal fifth arm by Hex duality. Trim a transverse path with one color change in each gap and join the contacts along the original arms. The screened annulus and cycle stars are common to all settings. Only the deterministic part of Lemma~6.4 is used on this shrinking annulus. The probability of the fifth arm is estimated by the uniform bound of Lemma~2.1 in \cite{critical}, with fixed-factor margins at both radii.

On the cycle, the inner join bit varies monotonically with $0,\absent,1$ at $x$ and is unaffected by any setting at $y$. Thus some color $b$ at $x$ reproduces the absent response for every setting of $y$, including absence at $y$. This follows by cutting at the cycle as in Section~\ref{sec:exchange}. If the color of $z$ is $b$, $\nabla^2_{z,w}F=0$. If its color is $1-b$, then $\nabla^2_{\bar z,\bar w}F=0$. The product can therefore contribute only on screen failure or the residual five-arm event. The latter costs at most $C(l/R_0)^2$ times $CA(b_\e,R_0)\le C\alpha_\e R_0^{-g}$ for the disjoint witness at $y$. After multiplication by $(mr)^2$, this is bounded by $C\e^{2\beta-g-(2+g)\delta}$ using $\alpha_\e\ge c\e^g$. Integrating over the support box keeps the bound uniform for prescribed $h$. With the positive limiting norm we obtain \eqref{eq:spectralclaim} with
\begin{equation}
         \kappa=\min\{2-g,\ \delta(1-1/p),\ 2\beta-g-(2+g)\delta\}
            =\frac{(2-g)^2}{8(g+2)^2}>0 .
         \label{eq:kappa}
\end{equation}
At fixed separated sites the same cycle error is $o(\alpha_\e)$ per selected site, using $l=\e^\beta$ and a fixed outer radius. The remaining sites contribute their own disjoint probe costs. This justifies using the balanced-turnover column identity at either absence bit. For nonnegative $h$ as in \eqref{eq:spectralclaim}, the weighted turnover and redraw generators have joint multipliers $P(h)$ and $C_m(h)$. The squared semigroup distance between turnover at exposure $Trh$ and redraw at exposure $2Trh$ is at most $T^2\E F^2\,\E_{\spec}|r(P-2C_m)(h)|^2$ by the scalar Lipschitz bound. The estimate takes expectation for each prescribed $h$ first. A test chosen from the sampled atoms could match their signs and yield $P(B)$ before scaling, since distinct Poisson chaos slots have distinct positions almost surely.

\section*{AI disclosure}

This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}